\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{bm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{cleveref}
\hypersetup{
  hidelinks,
  pdftitle={The Maximum Number of Directed 1-Factors in Tournaments},
  pdfauthor={Sze Chia-Hao},
  pdfsubject={Combinatorics (MSC 2020: 05C20, 05C30, 15A15)},
  pdfkeywords={tournaments, directed 1-factors, permanent, Sinkhorn scaling, Seidel matrix}
}
\setlist{itemsep=0.25em}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\title[Directed 1-Factors in Tournaments]{The Maximum Number of Directed 1-Factors in Tournaments}
\author{Sze Chia-Hao}
\address{Sichuan University}
\email{szechiahao@stu.scu.edu.cn}
\date{26 December 2026}
\subjclass[2020]{05C20 (primary); 05C30; 15A15}
\keywords{tournaments; directed 1-factors; permanent; Sinkhorn scaling; Seidel matrix}
\begin{document}
\begin{abstract}
Let $F(T)$ be the number of directed 1-factors in a tournament $T$, and let $F(n)$ be its maximum over all tournaments on $n$ vertices. We prove that, as $n\to\infty$,
\[
F(n)=\left(\frac{e^{-1}}{\cos 1}+o(1)\right)\frac{n!}{2^n}.
\]
The bound is asymptotically attained by $R_n$, where $R_n=T_n$ for odd $n$ and $R_n=T_{n+1}-v$ for even $n$. In particular, $F(n)=(1+o(1))F(R_n)$.
Our proof uses the permanent asymptotics, quantitative Sinkhorn scaling, and Seidel trace estimates of Divoux--Wang. For the global upper bound, we introduce a path--cycle contraction pattern that handles both complete directed cycles inside the exceptional set and fixed points of the contracted permutation.
\end{abstract}
\maketitle

\section{Introduction}

A \emph{tournament} $T$ is an orientation of a complete graph. Its adjacency matrix $A=A(T)$ is defined by $A_{ij}=1$ if $i\to j$ is an arc of $T$, and $A_{ij}=0$ otherwise. Thus $A_{ii}=0$, and $A_{ij}+A_{ji}=1$ whenever $i\ne j$.

A \emph{directed 1-factor} of $T$ is a collection of vertex-disjoint directed cycles whose union contains every vertex. Such a collection corresponds to a permutation with no fixed point and no 2-cycle supported by $A(T)$, and conversely. Consequently,
\[
F(T):=\operatorname{per}A(T)
\]
is precisely the number of directed 1-factors of $T$. Define
\[
F(n):=\max_{T\text{ a tournament on }n\text{ vertices}}F(T).
\]

For odd $n$, let $T_n$ have vertex set $\mathbb Z/n\mathbb Z$, with $i\to j$ if and only if
\[
j-i\pmod n\in\left\{1,2,\dots,\frac{n-1}{2}\right\}.
\]
Define
\[
R_n=\begin{cases}
T_n,&n\text{ odd},\\
T_{n+1}-v,&n\text{ even},
\end{cases}
\]
where $v$ is any vertex of $T_{n+1}$. By vertex-transitivity, the choice of $v$ does not affect $R_n$ up to isomorphism.

The extremal enumeration of Hamiltonian paths and cycles in tournaments has a long history. Alon \cite{alon} established an upper bound with a polynomial factor times the random-tournament expectation, and Friedgut and Kahn \cite{friedgut-kahn} subsequently improved the polynomial factor. Both arguments use permanent estimates for adjacency matrices. Wormald \cite{wormald} then constructed tournaments with substantially more Hamilton cycles than the random-tournament expectation and conjectured that examples based on the regular circulant tournament should approach the correct asymptotic value.

Divoux--Wang recently closed this asymptotic problem for Hamiltonian cycles \cite{dw}. Their proof uses permanent asymptotics, quantitative Sinkhorn scaling, and Seidel trace estimates. It identifies the same regular circulant construction as asymptotically optimal.

They also proposed the corresponding problem for directed 1-factors as a further direction. Since every Hamiltonian cycle is a directed 1-factor, this problem extends that line of work from Hamiltonian objects to all cycle types. The change is significant for the contraction argument: complete directed cycles may now occur inside the exceptional set, and the contracted permutation may have fixed points. These are the two new features that our pattern must retain.

\begin{theorem}\label{thm:main}
As $n\to\infty$,
\[
F(n)=\left(\frac{e^{-1}}{\cos 1}+o(1)\right)\frac{n!}{2^n}.
\]
Moreover,
\[
F(R_n)=\left(\frac{e^{-1}}{\cos 1}+o(1)\right)\frac{n!}{2^n},
\qquad
F(n)=(1+o(1))F(R_n).
\]
\end{theorem}

The second statement says that $R_n$ is asymptotically extremal. We do not claim that it is an exact maximizer for every finite $n$.

\subsection{Proof outline}
We begin with the upper bound, which contains most of the new combinatorial work. Let $T$ be a tournament on $n$ vertices. If $F(T)<e^{-1}n!/2^n$, the desired estimate already holds for all sufficiently large $n$. We may therefore assume that $T$ has at least this many directed 1-factors. This assumption gives us structural information: the Brégman--Minc inequality and a Stirling estimate show that the degrees cannot fluctuate too much. If many vertices retained a large degree imbalance, the permanent of the adjacency matrix would be too small to satisfy the lower bound on $F(T)$.

Section 6 turns this observation into a deletion procedure. We remove the set $S$ of vertices whose remaining imbalances exceed the threshold, with $|S|=O(\log^4n)$, and put $G=T-S$. The surviving tournament is nearly regular in both its row and column sums and its spectrum. More precisely, if $K$ is the normalized Seidel matrix of $G$, then $Q_0=J_N-I/N+K$ has row and column sums close to one, and its spectral defect is bounded away from one. This is the setting in which permanent estimates for nearly uniform doubly stochastic matrices become available.

There is still a combinatorial obstacle before those estimates can be used. A directed 1-factor of $T$ uses every vertex of $S$, so deleting $S$ destroys part of each factor. We keep track of exactly how a factor meets $S$. The arcs with both endpoints in $S$ form directed paths and complete directed cycles. Every path component has a recorded predecessor or successor in $G$, and this attachment information is included in a pattern $\pi$. Once the pattern is fixed, the remaining choices can be encoded by replacing a small number of rows and columns of $Q_0$ by uniform probability vectors. The resulting matrix is denoted by $Q_\pi$.

Two features of directed 1-factors make this modification more delicate than the Hamilton-cycle contraction. A complete cycle contained in $S$ uses all the arcs entering and leaving its vertices, so it must remain part of the pattern even though it creates no contracted transition. Separately, a cycle of the factor may contain exactly one vertex of $G$, in which case contraction produces a fixed point. The replacement support therefore keeps the recorded vertex whenever it belongs to $G$, including the relevant diagonal entry. These two provisions ensure that the map from a factor to its contracted permutation remains injective within each fixed pattern.

After this preparation, the count for a fixed pattern is governed by the permanent of $Q_\pi$. Since only polylogarithmically many rows and columns have been changed, $Q_\pi$ is a sparse modification of $Q_0$. Its permanent can be estimated by the method developed in Section 4. The first analytic step is Sinkhorn scaling: we write $D=\operatorname{diag}(e^x)Q_\pi\operatorname{diag}(e^y)$ with $D$ doubly stochastic. Every permutation uses exactly one entry from each row and column, so every weighted permanent changes by the same multiplicative factor. The quantitative form of scaling in (DW-3) makes this factor small, and the capacity identity in (DW-4) recovers it explicitly. We can then apply the permanent asymptotic in (DW-2) to $D$. Theorem \ref{thm:sparse} records the resulting estimate, including the determinant factor $W(K)$.

The next task is to sum these estimates over all patterns. Each path and cycle component has a weight determined by its length and by the row-sum vector of $K$. Isolated vertices and paths containing arcs contribute different weights, and the total contribution is controlled by the number of arcs inside $S$. Since $S$ is small, patterns with many such arcs are strongly suppressed. Complete cycles inside $S$ contribute to the component count without creating a transition in the contracted permutation. Keeping track of these distinctions gives Theorem \ref{thm:globalupper}, with the factor $e^{-1}W(K)$.

The factor $W(K)$ still depends on $G$, so the upper bound is not yet universal over tournaments. Section 3 shows that it is maximized asymptotically by the transitive tournament. The proof expands $W(K)$ as a series in the singular values of $K$ and applies the Seidel trace comparison term by term. The determinant for the transitive tournament is evaluated explicitly, yielding $W(K)\le\sec 1+O(N^{-1})$. The skew-symmetric determinant identity and the uniform Jacobi comparison needed in this computation are proved in Section 2.

There is one final technical point. We must sum over exponentially many patterns and then take a maximum over all tournaments, so a separate $o(1)$ error for each sequence of matrices is insufficient. Section 1.3 fixes the quantitative parameters once and for all, and Lemma \ref{lem:uniformization} converts sequence-level estimates into a common error for the whole dependent family. This allows the same error term to be factored out of the pattern sum and used uniformly for every $T$.

For the lower bound, we apply the same permanent and scaling framework directly to $R_n$. If $n$ is odd, $R_n$ is regular and the computation is particularly clean. If $n$ is even, $R_n$ is obtained by deleting one vertex from $T_{n+1}$, so a small Sinkhorn scaling is again needed. The determinant for $R_n$ is evaluated using the circulant structure and (DW-6), which produces the constant $\sec 1$. The permanent normalization and the scaling factor contribute $e^{-1}$. This proves Theorem \ref{thm:lower}, and the resulting lower bound matches the upper bound established above. Section 8 combines the two bounds to complete the proof of Theorem \ref{thm:main}.

\subsection{Matrix notation}

Let $\mathbf 1_N$ be the all-ones vector and set
\[
J_N=\mathbf 1_N\mathbf 1_N^T/N.
\]
For a matrix $M$, let $\|M\|_F$, $\|M\|_{\mathrm{op}}$, and $\|M\|_{\max}$ denote its Frobenius norm, operator norm, and maximum absolute entry, respectively. Its permanent is denoted by $\operatorname{per}M$.

The \emph{Seidel matrix} of a tournament $T$ is $C=A-A^T$, and its normalized Seidel matrix is $K=C/N$, where $N$ is the number of vertices. Define
\[
Q_0:=J_N-\frac IN+K=\frac{2A}{N},
\qquad
W(K):=\det(I-K^TK)^{-1/2}.
\]
The second identity holds entrywise: the diagonal is zero, and the off-diagonal identity follows from $A_{ij}+A_{ji}=1$. More generally, for any real square matrix $X$ with $\|X\|_{\mathrm{op}}<1$, set
\[
W(X):=\det(I-X^TX)^{-1/2}.
\]
The hypothesis ensures that $I-X^TX$ is positive definite.

For a real matrix $X$, write $|X|=(X^TX)^{1/2}$. Thus $\operatorname{tr}|X|^{2m}$ is the sum of the $2m$th powers of the singular values of $X$. Let $U_N$ be the Seidel matrix of the transitive tournament: $(U_N)_{ij}=1$ for $i<j$, $(U_N)_{ij}=-1$ for $i>j$, and $(U_N)_{ii}=0$.

If $Q$ is a nonnegative matrix with positive row and column sums, its capacity is
\[
\operatorname{cap}(Q)=\inf_{z\in\mathbb R_{>0}^N}
\frac{\prod_{i=1}^N(Qz)_i}{\prod_{i=1}^Nz_i}.
\]

\subsection{Uniformity convention for errors}

All $o(1)$ errors are taken as $N\to\infty$ or $n\to\infty$, as appropriate. When a statement involves fixed parameters such as $A_0$, $L$, $\rho$, or the implicit constant in an exceptional-set bound, the rate may depend on these parameters and on the rates of the other $o(1)$ hypotheses, but is otherwise uniform over all matrices and tournaments satisfying them. This uniformity is essential when summing over exponentially many patterns.

\begin{lemma}[Uniformization over a dependent family]\label{lem:uniformization}
Let $\mathcal X_N$ be nonempty parameter sets belonging to a fixed quantitative class, with all parameter bounds and moduli in the hypotheses held fixed, and let $f_N,g_N:\mathcal X_N\to\mathbb R$ satisfy $g_N(x)\ge0$ for all $N,x$. Assume that for every sequence $x_N\in\mathcal X_N$ there exist $\varepsilon_N\to0$ and $N_0$ such that
\[
f_N(x_N)\le(1+\varepsilon_N)g_N(x_N)\qquad(N\ge N_0).
\]
Then there exist a single sequence $\varepsilon'_N\to0$ and a single $N_0$ such that
\[
f_N(x)\le(1+\varepsilon'_N)g_N(x)
\qquad(N\ge N_0,\ x\in\mathcal X_N).
\]
\end{lemma}
\begin{proof}
Fix $k\ge0$ and put $c_k=1/(k+1)$. There is $M_k$ such that $f_N(x)\le(1+c_k)g_N(x)$ for all $N\ge M_k$ and all $x\in\mathcal X_N$. Otherwise, for arbitrarily large $N$ choose a bad $x_N$ with $f_N(x_N)>(1+c_k)g_N(x_N)$, and choose an arbitrary member elsewhere; applying the sequence hypothesis to this sequence and using $g_N\ge0$ and $1+\varepsilon_N<1+c_k$ for large $N$ gives a contradiction. Replace $M_k$ by an increasing sequence with $M_k\ge k+1$. For large $N$ let $r(N)=\min\{k:N<M_k\}$ and set $\varepsilon'_N=1/r(N)$. Then $\varepsilon'_N\to0$; choosing $N\ge M_0$ (so $r(N)\ge1$) gives $N\ge M_{r(N)-1}$ and hence $f_N(x)\le(1+1/r(N))g_N(x)$ for every $x\in\mathcal X_N$.
\end{proof}

Every uniform assertion below over a dependent family of matrices, patterns, or tournaments is understood through Lemma \ref{lem:uniformization}, with all quantitative bounds and moduli in the hypotheses held fixed.

\subsection{External results}

We now record the six results from Divoux--Wang \cite{dw} used below, retaining their original numbering. All new mathematical claims are proved in this paper. For further background on permanent asymptotics and diagonal scaling, see McCullagh \cite{mccullagh}, Sinkhorn \cite{sinkhorn}, and Sinkhorn--Knopp \cite{sinkhorn-knopp}.

\textbf{(DW-1, Lemma 2.5).} The Seidel matrix $C$ of any tournament on $N$ vertices satisfies
\[
\|C\|_{\mathrm{op}}\le \cot\frac{\pi}{2N}.
\]

\textbf{(DW-2, Proposition 3.1).} Fix $A_0<\infty$ and $\rho<1$. If $D=J_N+B$ is doubly stochastic and
\[
\|B\|_{\max}\le A_0/N,
\qquad \|B\|_{\mathrm{op}}\le\rho,
\]
then, uniformly,
\[
\frac{N^N\operatorname{per}D}{N!}
=(1+o(1))\det(I-B^TB)^{-1/2}.
\]

\textbf{(DW-3, Proposition 4.1).} Fix $A_0<\infty$ and $\rho<1$. Let $Q$ be a nonnegative $N\times N$ matrix with positive row and column sums and with $\|Q\|_{\max}\le A_0/N$. Put
\[
u=Q\mathbf 1_N-\mathbf 1_N,\qquad
v=Q^T\mathbf 1_N-\mathbf 1_N,
\]
and
\[
P=\operatorname{diag}(Q\mathbf 1_N)^{-1/2}Q
\operatorname{diag}(Q^T\mathbf 1_N)^{-1/2}.
\]
If
\[
\sigma_2(P)\le\rho+o(1)
\]
and
\[
\|u\|_\infty+\|v\|_\infty+
\frac{\|u\|_2+\|v\|_2}{\sqrt N}=o(1),
\]
then there are $x,y\in\mathbb R^N$ such that
\[
D=\operatorname{diag}(e^x)Q\operatorname{diag}(e^y)
\]
is doubly stochastic, and
\[
\|x\|_2+\|y\|_2=O(\|u\|_2+\|v\|_2),
\qquad
\|x\|_\infty+\|y\|_\infty=o(1).
\]

In all applications below, the displayed $o(1)$ hypotheses in (DW-2) and (DW-3) are understood in the uniform sense of Section 1.3; in (DW-3), $\|u\|_\infty+\|v\|_\infty=o(1)$ in particular gives $1+u_i,1+v_j>1/2$ for all sufficiently large $N$.

\textbf{(DW-4, Lemma 6.3).} If $D=\operatorname{diag}(e^x)Q\operatorname{diag}(e^y)$ is doubly stochastic, then
\[
\operatorname{cap}(Q)=\exp\left(-\sum_{i=1}^N(x_i+y_i)\right).
\]

\textbf{(DW-5, Lemma 7.2).} For every Seidel matrix $C$ of a tournament on $N$ vertices and every integer $m\ge1$,
\[
\operatorname{tr}|C|^{2m}\le\operatorname{tr}|U_N|^{2m}.
\]

\textbf{(DW-6, Lemma 9.1).} If $K$ is the normalized Seidel matrix of $R_n$, then for every $z\in\mathbb C$,
\[
\det(I-zK)=
\sum_{j=0}^{\lfloor n/2\rfloor}\binom n{2j}\frac{z^{2j}}{n^{2j}}.
\]

We also use the classical Brégman--Minc bound \cite{bregman}. If $A$ is a $0$--$1$ matrix whose $i$th row sum is a positive integer $r_i$, then
\[
\operatorname{per}A\le\prod_{i=1}^N(r_i!)^{1/r_i}.
\]

\subsection{Organization of this paper}
Section 2 contains the two determinant tools used throughout the paper, and Section 3 establishes the universal upper bound for $W(K)$. Section 4 develops the permanent estimate for sparsely modified matrices. Section 5 proves the lower bound for $R_n$, and Section 6 constructs the exceptional set used in the upper bound. Section 7 introduces the path--cycle pattern and proves the upper bound for all tournaments. Section 8 combines these estimates to prove the main theorem, and Section 9 concludes with two examples.

\clearpage
\tableofcontents
\clearpage

\section{Determinant tools}

We prove the two determinant estimates used later: a skew-symmetric determinant identity and a uniform Jacobi comparison.

\subsection{An identity for skew-symmetric matrices}

\begin{lemma}\label{lem:skewdet}
If $X$ is real skew-symmetric and $\|X\|_{\mathrm{op}}<1$, then
\[
\sqrt{\det(I-X^TX)}=\det(I-iX)>0.
\]
Consequently, $W(X)=\det(I-iX)^{-1}$.
\end{lemma}

\begin{proof}
Since $X^TX=-X^2$,
\[
\det(I-X^TX)=\det(I+X^2)
=\det(I-iX)\det(I+iX).
\]
Also $I+iX=(I-iX)^T$, so the two determinants on the right coincide. Thus the left-hand side equals $\det(I-iX)^2$.

If the nonzero eigenvalues of $X$ are $\pm i\lambda_1,\dots,\pm i\lambda_r$ with $\lambda_j\in(0,1)$ (after choosing the sign of each pair), then
\[
\det(I-iX)=\prod_{j=1}^r(1-\lambda_j^2)>0.
\]
Taking the positive square root proves the claim.
\end{proof}

\subsection{A uniform Jacobi comparison}

\begin{lemma}\label{lem:jacobi}
Let $B,K$ be real $N\times N$ matrices such that
\[
\|B-K\|_F=o(1),\qquad \|B\|_F+\|K\|_F=O(1),
\]
and suppose that there is a fixed $r<1$ such that, for all sufficiently large $N$,
\[
\|B\|_{\mathrm{op}},\|K\|_{\mathrm{op}}\le r.
\]
Then, uniformly,
\[
\det(I-B^TB)^{-1/2}
=(1+o(1))\det(I-K^TK)^{-1/2}.
\]
\end{lemma}

\begin{proof}
Set
\[
H_0=K^TK,\qquad H_1=B^TB,\qquad
H_t=(1-t)H_0+tH_1\quad(0\le t\le1).
\]
Each $H_t$ is positive semidefinite and has eigenvalues in $[0,r^2]$. Hence $I-H_t$ is positive definite and
\[
\|(I-H_t)^{-1}\|_{\mathrm{op}}\le(1-r^2)^{-1}. \tag{2.1}
\]
Write $\Delta=B-K$, so that
\[
H_1-H_0=B^T\Delta+\Delta^TK. \tag{2.2}
\]
Jacobi's identity gives
\[
\frac{d}{dt}\log\det(I-H_t)
=-\operatorname{tr}\big((I-H_t)^{-1}(H_1-H_0)\big). \tag{2.3}
\]
Let $M_t=(I-H_t)^{-1}$. By cyclicity of the trace and Frobenius--Cauchy--Schwarz,
\[
\begin{aligned}
|\operatorname{tr}(M_t B^T\Delta)|
 &=|\operatorname{tr}(\Delta M_t B^T)|
 \le \|\Delta\|_F\|M_t B^T\|_F
 \le \|\Delta\|_F\|M_t\|_{\mathrm{op}}\|B\|_F,\\
|\operatorname{tr}(M_t \Delta^T K)|
 &=|\operatorname{tr}(K M_t\Delta^T)|
 \le \|K\|_F\|M_t\|_{\mathrm{op}}\|\Delta\|_F .
\end{aligned}
\]
Adding these two bounds, using (2.1) and (2.2), we obtain
\[
\begin{aligned}
&\left|\operatorname{tr}\big((I-H_t)^{-1}(H_1-H_0)\big)\right|\\
&\qquad\le(1-r^2)^{-1}\|\Delta\|_F(\|B\|_F+\|K\|_F)
=o(1),
\end{aligned}
\]
uniformly in $0\le t\le1$. Integrating (2.3) from $0$ to $1$ gives
\[
\log\det(I-H_1)-\log\det(I-H_0)=o(1).
\]
Exponentiating and raising to the power $-1/2$ finishes the proof.
\end{proof}

\section{A universal upper bound for \texorpdfstring{$W(K)$}{W(K)}}

We next prove the universal upper bound for $W(K)$ over all normalized tournament Seidel matrices of a fixed order. The proof first compares the singular values with those of the transitive tournament and then evaluates the determinant explicitly.

\begin{theorem}\label{thm:Wbound}
For every $N\ge1$ and every normalized Seidel matrix $K$ of a tournament on $N$ vertices,
\[
W(K)\le W(U_N/N)<\sec1.
\]
Moreover $W(U_N/N)=\sec1+O(N^{-1})$, and therefore
\[
W(K)\le W(U_N/N)=\sec1+O(N^{-1})
\]
uniformly over all normalized tournament Seidel matrices $K$ of order $N$.
\end{theorem}

\begin{proof}
We proceed in four steps.

\medskip\noindent\textbf{Step 1: expand $\log W(K)$ as a singular-value series.}
Every row and column of $K$ has absolute entries summing to $(N-1)/N$. Schur's test gives
\[
\|K\|_{\mathrm{op}}\le\frac{N-1}{N}=:\eta<1. \tag{3.1}
\]
The same estimate holds for $U_N/N$.

For the moment, let $X$ be any real $N\times N$ matrix with $\|X\|_{\mathrm{op}}\le\eta<1$, and let $\sigma_1,\dots,\sigma_N$ be its singular values. Then
\[
\begin{aligned}
\log W(X)
&=-\frac12\sum_{r=1}^N\log(1-\sigma_r^2)\\
&=\sum_{r=1}^N\sum_{m=1}^{\infty}\frac{\sigma_r^{2m}}{2m}
=\sum_{m=1}^{\infty}\frac{\operatorname{tr}|X|^{2m}}{2m}.
\end{aligned} \tag{3.2}
\]
The interchange is justified by Tonelli's theorem because all terms are nonnegative. Moreover,
\[
\sum_{r,m}\frac{\sigma_r^{2m}}{2m}
\le-\frac N2\log(1-\eta^2)<\infty,
\]
so the series converges absolutely.

\medskip\noindent\textbf{Step 2: apply the trace comparison term by term.}
Applying (DW-5) to $X=K=C/N$ yields
\[
\operatorname{tr}|K|^{2m}
=N^{-2m}\operatorname{tr}|C|^{2m}
\le N^{-2m}\operatorname{tr}|U_N|^{2m}
=\operatorname{tr}|U_N/N|^{2m}. \tag{3.3}
\]
Substitution into (3.2), with all coefficients positive, gives
\[
\log W(K)\le\log W(U_N/N),
\]
and therefore
\[
W(K)\le W(U_N/N). \tag{3.4}
\]
This comparison is performed at each fixed $N$; no limit in $N$ is interchanged with the infinite series.

\medskip\noindent\textbf{Step 3: evaluate the determinant for the transitive tournament.}
For any $z\in\mathbb C$, expansion by principal minors gives
\[
\det(I-zU_N/N)
=\sum_{S\subseteq[N]}(-z/N)^{|S|}\det(U_N[S]). \tag{3.5}
\]
Every odd skew-symmetric matrix has determinant zero. If $|S|=2j$, then $U_N[S]$ is again the Seidel matrix of a transitive tournament. Writing $V=U_N[S]$ (of size $2j$), expansion along the first row and induction give
\[
\operatorname{pf}(V)=\sum_{\ell=2}^{2j}(-1)^\ell
  \operatorname{pf}\bigl(V[\{1,\ell\}^c]\bigr)=1,
\]
since there are $2j-1$ terms with alternating signs. Hence $\det(U_N[S])=1$. Therefore (3.5) becomes
\[
\det(I-zU_N/N)
=\sum_{j=0}^{\lfloor N/2\rfloor}
\binom N{2j}(z/N)^{2j}. \tag{3.6}
\]
By (3.1), Lemma \ref{lem:skewdet} applies to $U_N/N$. Taking $z=i$ in (3.6) gives
\[
W(U_N/N)=d_N^{-1},
\]
where
\[
d_N:=\sum_{j=0}^{\lfloor N/2\rfloor}
(-1)^j\binom N{2j}N^{-2j}
=\det(I-iU_N/N)>0. \tag{3.7}
\]
Since the odd binomial terms are purely imaginary,
\[
d_N=\operatorname{Re}(1+i/N)^N. \tag{3.8}
\]

\medskip\noindent\textbf{Step 4: compute the limit and the error.}
In polar form,
\[
d_N=r_N\cos\theta_N,\qquad
r_N=(1+N^{-2})^{N/2},\qquad
\theta_N=N\arctan(N^{-1}). \tag{3.9}
\]
Because $0<\theta_N<1$, we have $\cos\theta_N>\cos1>0$; also $r_N>1$, so $d_N>\cos1$. Together with (3.4), this proves $W(K)\le W(U_N/N)<\sec1$.

Using $\log(1+x)=x+O(x^2)$ and $\arctan x=x+O(x^3)$ gives
\[
\log r_N=O(N^{-1}),\qquad
\theta_N=1+O(N^{-2}).
\]
Thus
\[
r_N=1+O(N^{-1}),\qquad
\cos\theta_N=\cos1+O(N^{-2}),
\]
and consequently
\[
d_N=\cos1+O(N^{-1}),\qquad
W(U_N/N)=d_N^{-1}=\sec1+O(N^{-1}).
\]
This completes the proof.
\end{proof}

\section{Sparse permanent estimates}

We first isolate the analytic estimate needed for the contraction patterns.

\begin{definition}\label{def:sparse}
Let $Q_0$ be a nonnegative $N\times N$ matrix and fix constants $A_0,L<\infty$. A matrix $Q$ is an \emph{$A_0$-sparse modification} of $Q_0$ if there are sets $R,C\subseteq[N]$ with $|R|+|C|\le L(1+\log^4N)$, and probability vectors $p^{(i)}\ (i\in R)$ and $q^{(j)}\ (j\in C)$, all of whose coordinates are at most $A_0/N$, such that
\[
Q_{ij}=\begin{cases}
(Q_0)_{ij},&i\notin R,\ j\notin C,\\
p^{(i)}_j,&i\in R,\ j\notin C,\\
q^{(j)}_i,&i\notin R,\ j\in C,\\
0,&i\in R,\ j\in C.
\end{cases}
\]
The constant $L$ is fixed throughout and is suppressed from the notation;
all subsequent error terms may depend on $L$.
\end{definition}

\begin{theorem}\label{thm:sparse}
Fix $A_0,L<\infty$ and $\rho<1$. Let $T$ be a tournament on $N$ vertices with normalized Seidel matrix $K$, and suppose that
\[
\|K\mathbf 1_N\|_\infty\,\|K\mathbf 1_N\|_2^2=o(1),
\qquad \|K\|_{\mathrm{op}}\le\rho.
\]
If $Q$ is an $A_0$-sparse modification of $Q_0=J_N-I/N+K$, then, uniformly,
\[
\frac{N^N\operatorname{per}Q}{N!}
\le(1+o(1))
\exp\left(\sum_{i,j=1}^NQ_{ij}-N\right)W(K).
\]
In particular, no condition $\operatorname{diag}Q=0$ is required. The uniform $o(1)$ here is understood through Lemma \ref{lem:uniformization}, with $A_0,L,\rho$ and the modulus in the mixed row-sum hypothesis fixed.
\end{theorem}

\begin{proof}
\medskip\noindent\textbf{Step 1: verify the hypotheses of quantitative Sinkhorn scaling.}
Let $R,C$ be the sets in Definition \ref{def:sparse}, and write $s_N=|R|+|C|\le L(1+\log^4N)$, so in particular $s_N/N=o(1)$. Since $\|Q_0\|_{\max}\le2/N$,
\[
\|Q\|_{\max}\le(A_0+2)/N. \tag{4.1}
\]
Put $u=Q\mathbf 1-\mathbf 1$ and $v=Q^T\mathbf 1-\mathbf 1$. By the definition of a sparse modification,
\[
u_i=\begin{cases}
(K\mathbf 1)_i-1/N+O(|C|/N),&i\notin R,\\
O(|C|/N),&i\in R,
\end{cases}
\]
and
\[
v_j=\begin{cases}
-(K\mathbf 1)_j-1/N+O(|R|/N),&j\notin C,\\
O(|R|/N),&j\in C.
\end{cases} \tag{4.2}
\]
Here the mass of a replacement probability vector on the coordinates that remain is $1-O(|C|/N)$ or $1-O(|R|/N)$, respectively.

By hypothesis,
\[
\|K\mathbf 1\|_\infty^3
\le\|K\mathbf 1\|_\infty\|K\mathbf 1\|_2^2=o(1),
\]
so $\|K\mathbf 1\|_\infty=o(1)$. Thus (4.2) gives
\[
\|u\|_\infty+\|v\|_\infty=o(1),
\qquad
\frac{\|u\|_2+\|v\|_2}{\sqrt N}=o(1). \tag{4.3}
\]

More explicitly, from (4.2),
\[
\|u\|_2\le \|K\mathbf1_N\|_2+N^{-1/2}+C_A\frac{|C|}{\sqrt N},\qquad
\|v\|_2\le \|K\mathbf1_N\|_2+N^{-1/2}+C_A\frac{|R|}{\sqrt N}
\]
for a fixed constant $C_A$. Hence, using $\|K\mathbf1_N\|_2\le\sqrt N\,\|K\mathbf1_N\|_\infty$,
\[
\frac{\|u\|_2+\|v\|_2}{\sqrt N}
\le 2\|K\mathbf1_N\|_\infty+\frac{2}{N}+C_A\frac{|R|+|C|}{N}=o(1),
\]
because $|R|+|C|\le s_N=o(N)$. In particular, for all sufficiently large $N$, every row and column sum of $Q$ belongs to $(1/2,3/2)$. Thus $P$ is well defined, and so is $\operatorname{cap}(Q)$ in Step 3 below.

Set
\[
P=\operatorname{diag}(\mathbf1+u)^{-1/2}Q
\operatorname{diag}(\mathbf1+v)^{-1/2}=L'QR'.
\]
By (4.3), $\|L'-I\|_{\mathrm{op}}+\|R'-I\|_{\mathrm{op}}=o(1)$ and $\|L'\|_{\mathrm{op}}+\|R'\|_{\mathrm{op}}=O(1)$. By the row and column sum bounds above, Schur's test gives $\|Q\|_{\mathrm{op}}=O(1)$, so
\[
\|P-Q\|_{\mathrm{op}}=o(1). \tag{4.4}
\]
On the other hand, $Q-Q_0$ is supported on rows in $R$ or columns in $C$, and each entry is $O(1/N)$. Hence
\[
\|Q-Q_0\|_{\mathrm{op}}\le\|Q-Q_0\|_F
=O\left(\frac{\sqrt{N(|R|+|C|)}}N\right)
=O\left(\sqrt{\frac{s_N}{N}}\right)=o(1). \tag{4.5}
\]
It follows that $\|P-Q_0\|_{\mathrm{op}}=o(1)$. Weyl's inequality for singular values gives $|\sigma_2(P)-\sigma_2(Q_0)|\le\|P-Q_0\|_{\mathrm{op}}=o(1)$, and $J_N$ has rank one. Eckart--Young therefore gives
\[
\begin{aligned}
\sigma_2(P)
&\le\sigma_2(Q_0)+o(1)\\
&\le\|Q_0-J_N\|_{\mathrm{op}}+o(1)\\
&=\|K-I/N\|_{\mathrm{op}}+o(1)
\le\rho+o(1).
\end{aligned} \tag{4.6}
\]
The bound (4.1) gives $\|Q\|_{\max}\le(A_0+2)/N$ with $A_0+2$ a fixed finite constant, (4.3) gives the two smallness conditions, and (4.6) gives $\sigma_2(P)\le\rho+o(1)$; hence (DW-3), applied with the fixed constant $A_0+2$ and this $\rho$, applies. There are $x,y\in\mathbb R^N$ such that
\[
D=\operatorname{diag}(e^x)Q\operatorname{diag}(e^y)
\]
is doubly stochastic, and
\[
\|x\|_2+\|y\|_2=o(\sqrt N),
\qquad \|x\|_\infty+\|y\|_\infty=o(1). \tag{4.7}
\]

\medskip\noindent\textbf{Step 2: compare $D-J_N$ with $K$ and apply the permanent asymptotic.}
Put $B=D-J_N$. By (4.7), $\max_{i,j}|e^{x_i+y_j}-1|=o(1)$, and by (4.1), $\|Q\|_F\le N\|Q\|_{\max}=O(1)$. Thus
\[
\|D-Q\|_F
\le\|Q\|_F\max_{i,j}|e^{x_i+y_j}-1|=o(1).
\]
Together with (4.5) and $\|I/N\|_F=N^{-1/2}$, this yields
\[
\|B-K\|_F
\le\|D-Q\|_F+\|Q-Q_0\|_F+\|I/N\|_F=o(1). \tag{4.8}
\]
Since $\|K\|_F\le1$, we have $\|B\|_F=O(1)$. Also, for sufficiently large $N$, with $r=(1+\rho)/2<1$,
\[
\|B\|_{\mathrm{op}}
\le\|K\|_{\mathrm{op}}+\|B-K\|_F
\le\rho+o(1)\le r. \tag{4.9}
\]
Finally, by (4.1) and (4.7), for all sufficiently large $N$, $\|D\|_{\max}\le(2A_0+4)/N$, and hence $\|B\|_{\max}\le(2A_0+5)/N$; indeed $e^{x_i+y_j}\le2$ eventually. Thus (DW-2), with the fixed constants $2A_0+5$ and $r=(1+\rho)/2$, yields
\[
\frac{N^N\operatorname{per}D}{N!}
=(1+o(1))W(B). \tag{4.10}
\]
By (4.8), (4.9), and Lemma \ref{lem:jacobi},
\[
W(B)=(1+o(1))W(K). \tag{4.11}
\]

\medskip\noindent\textbf{Step 3: undo the scaling and use the capacity bound.}
Let $s=\sum_{i=1}^N(x_i+y_i)$. Every permutation uses each row and each column exactly once, so
\[
\operatorname{per}D=e^s\operatorname{per}Q.
\]
By (DW-4), $\operatorname{cap}(Q)=e^{-s}$, and consequently
\[
\operatorname{per}Q=\operatorname{cap}(Q)\operatorname{per}D. \tag{4.12}
\]
Taking $z=\mathbf 1$ in the definition of capacity and using $\log(1+a)\le a$ gives
\[
\begin{aligned}
\operatorname{cap}(Q)
&\le\prod_{i=1}^N(Q\mathbf1)_i
=\prod_{i=1}^N(1+u_i)\\
&\le\exp\left(\sum_i u_i\right)
=\exp\left(\sum_{i,j}Q_{ij}-N\right)=:E_Q.
\end{aligned} \tag{4.13}
\]
Combining (4.10)--(4.13), we obtain
\[
\begin{aligned}
\frac{N^N\operatorname{per}Q}{N!}
&=\operatorname{cap}(Q)(1+o(1))W(B)\\
&\le E_Q(1+o(1))W(B)
=(1+o(1))E_QW(K).
\end{aligned}
\]
This proves the theorem. In the Hamilton-cycle argument, the zero diagonal was used to compare $\det(I-B)$. There is no such numerator in the permanent estimate, so no zero-diagonal assumption is needed here.

More precisely, the multiplicative error can be chosen to be $1+\varepsilon_N$ with $\varepsilon_N\to0$, where the single sequence $(\varepsilon_N)$ depends only on $A_0,L,\rho$ and the rate in the mixed row-sum hypothesis. Indeed, the Sinkhorn error is controlled by (4.3), the permanent asymptotic uses the fixed parameters $2A_0+5$ and $r$, and the Jacobi comparison is controlled by the uniform estimates (4.5) and (4.8). Thus, by Lemma \ref{lem:uniformization}, the same $\varepsilon_N$ serves every admissible $Q$ and $K$ in a fixed quantitative class.
\end{proof}

\medskip\noindent\textbf{Normalization remark.} For the unmodified matrix $Q_0=2A/N$, we have $\sum_{i,j}(Q_0)_{ij}=N-1$, so $E_{Q_0}=e^{-1}$. This factor will be retained in the final constant.

\section{The lower bound for \texorpdfstring{$R_n$}{Rn}}

We now evaluate the asymptotic permanent of $R_n$, thereby proving the lower bound in Theorem \ref{thm:main}. The odd and even cases are treated together, with a small Sinkhorn scaling required in the latter.

\begin{theorem}\label{thm:lower}
For both parities of $n$,
\[
F(R_n)=\left(\frac{e^{-1}}{\cos1}+o(1)\right)\frac{n!}{2^n}.
\]
Consequently,
\[
F(n)\ge\left(\frac{e^{-1}}{\cos1}-o(1)\right)\frac{n!}{2^n}.
\]
\end{theorem}

\begin{proof}
Let $A=A(R_n)$, $K=(A-A^T)/n$, and
\[
Q=\frac{2A}{n}=J_n-\frac In+K.
\]

\medskip\noindent\textbf{Step 1: row and column sums and Sinkhorn scaling.}
For odd $n$, every row and column of $Q$ sums to $1-1/n$. For even $n$, after deleting a vertex of $T_{n+1}$, every remaining vertex has outdegree and indegree $n/2$ or $n/2-1$, so every row and column sums to $1$ or $1-2/n$. Therefore, with $u=Q\mathbf1-\mathbf1$ and $v=Q^T\mathbf1-\mathbf1$,
\[
\|u\|_\infty+\|v\|_\infty=O(n^{-1}),
\qquad
\|u\|_2+\|v\|_2=O(n^{-1/2}). \tag{5.1}
\]
For all sufficiently large $n$, all row and column sums are at least $1-2/n>0$; hence $P$ below and $\operatorname{cap}(Q)$ are well defined, and (DW-3) is applicable.

Also, in every case,
\[
\sum_{i,j}Q_{ij}=n-1. \tag{5.2}
\]

Set $P=\operatorname{diag}(\mathbf1+u)^{-1/2}Q\operatorname{diag}(\mathbf1+v)^{-1/2}$. Schur's test gives $\|Q\|_{\mathrm{op}}\le1$, and (5.1) gives
\[
\|P-Q\|_{\mathrm{op}}=O(n^{-1}). \tag{5.3}
\]
Take the rank-one matrix $R=P\mathbf1\mathbf1^T/n$. Since $R\mathbf1=P\mathbf1$, we have $(P-R)\mathbf1=0$; hence $\|P-R\|_{\mathrm{op}}=\sup_{z\perp\mathbf1,\ \|z\|_2=1}\|Pz\|_2$. Eckart--Young and the fact that $J_n$ vanishes on $\mathbf1^\perp$ give
\[
\begin{aligned}
\sigma_2(P)
&\le\|P-R\|_{\mathrm{op}}
\le\sup_{z\perp\mathbf1,\ \|z\|_2=1}\|Pz\|_2\\
&\le\|K\|_{\mathrm{op}}+\frac1n+\|P-Q\|_{\mathrm{op}}\\
&\le\frac1n\cot\frac{\pi}{2n}+O(n^{-1})
=\frac2\pi+o(1).
\end{aligned} \tag{5.4}
\]
Here we used $Qz=(K-I/n)z$ for $z\perp\mathbf1$ and (DW-1).

Fix $\rho\in(2/\pi,1)$. By (5.1), (5.4), and $\|Q\|_{\max}\le2/n$, (DW-3) gives $x,y\in\mathbb R^n$ such that
\[
D=\operatorname{diag}(e^x)Q\operatorname{diag}(e^y)
\]
is doubly stochastic, and
\[
\|x\|_2+\|y\|_2=O(n^{-1/2}),
\qquad
\|x\|_\infty+\|y\|_\infty=o(1). \tag{5.5}
\]

\medskip\noindent\textbf{Step 2: estimate the scaling factor precisely.}
Define
\[
s=\sum_{i=1}^n(x_i+y_i).
\]
Since $\sum_{i,j}D_{ij}=n$, expansion using (5.2) gives
\[
n=\sum_{i,j}Q_{ij}e^{x_i+y_j}
=n-1+s+\langle u,x\rangle+\langle v,y\rangle+E, \tag{5.6}
\]
where
\[
E=\sum_{i,j}Q_{ij}(e^{x_i+y_j}-1-x_i-y_j).
\]
Cauchy--Schwarz, (5.1), and (5.5) yield
\[
|\langle u,x\rangle+\langle v,y\rangle|=O(n^{-1}). \tag{5.7}
\]
For sufficiently large $n$, all $x_i+y_j$ are uniformly bounded, so there is an absolute constant $C$ such that $|e^t-1-t|\le Ct^2$. Since every row and column of $Q$ sums to at most $1$,
\[
\begin{aligned}
|E|
&\le C\sum_{i,j}Q_{ij}(x_i+y_j)^2\\
&\le2C\sum_{i,j}Q_{ij}(x_i^2+y_j^2)\\
&\le2C(\|x\|_2^2+\|y\|_2^2)=O(n^{-1}).
\end{aligned} \tag{5.8}
\]
Substituting (5.7) and (5.8) into (5.6) gives
\[
s=1+O(n^{-1}),
\qquad e^{-s}=e^{-1}(1+O(n^{-1})). \tag{5.9}
\]
Every permutation uses each row and each column exactly once, so summing over all permutations gives the exact identity
\[
\operatorname{per}Q=e^{-s}\operatorname{per}D. \tag{5.10}
\]

\medskip\noindent\textbf{Step 3: apply the permanent estimate and evaluate the determinant.}
Let $B=D-J_n$. By (5.5), $\varepsilon_n:=\max_{i,j}|e^{x_i+y_j}-1|=o(1)$. Also $\|Q\|_F\le n\|Q\|_{\max}\le2$, so
\[
\|D-Q\|_F\le\varepsilon_n\|Q\|_F=o(1).
\]
Since $Q-J_n=K-I/n$,
\[
\|B-K\|_F\le\|D-Q\|_F+\|I/n\|_F=o(1). \tag{5.11}
\]
Moreover $\|K\|_F^2=(n-1)/n<1$, so $\|B\|_F=O(1)$, and (DW-1) gives
\[
\|B\|_{\mathrm{op}}\le\|K\|_{\mathrm{op}}+\|B-K\|_F
\le\frac2\pi+o(1). \tag{5.12}
\]
On the other hand, $\|D\|_{\max}\le(2/n)(1+o(1))$, so $\|B\|_{\max}\le4/n$ for sufficiently large $n$. With the $\rho\in(2/\pi,1)$ fixed above, (DW-1) gives $\|K\|_{\mathrm{op}}\le2/\pi$ and (5.12) gives $\|B\|_{\mathrm{op}}\le2/\pi+o(1)$; hence $\|B\|_{\mathrm{op}},\|K\|_{\mathrm{op}}\le\rho$ for all sufficiently large $n$. Thus (DW-2) applies with the fixed constants $A_0=4$ and this $\rho$, and Lemma \ref{lem:jacobi} applies with $r=\rho$. Consequently (DW-2) gives
\[
\frac{n^n\operatorname{per}D}{n!}
=(1+o(1))W(B).
\]
By (5.11), (5.12), and Lemma \ref{lem:jacobi},
\[
\frac{n^n\operatorname{per}D}{n!}
=(1+o(1))W(K). \tag{5.13}
\]
By (DW-1), $\|K\|_{\mathrm{op}}\le n^{-1}\cot\frac{\pi}{2n}<2/\pi<1$, so Lemma \ref{lem:skewdet} gives $W(K)=\det(I-iK)^{-1}$. Taking $z=i$ in (DW-6), we get
\[
\det(I-iK)
=\sum_{j=0}^{\lfloor n/2\rfloor}(-1)^j\binom n{2j}n^{-2j}
=\operatorname{Re}(1+i/n)^n
=\cos1+o(1). \tag{5.14}
\]
Combining (5.13) and (5.14) gives
\[
\frac{n^n\operatorname{per}D}{n!}
=(1+o(1))(\sec1+o(1))
=\sec1+o(1). \tag{5.15}
\]

\medskip\noindent\textbf{Step 4: undo the scaling.}
Because $A=(n/2)Q$, (5.9), (5.10), and (5.15) imply
\[
\begin{aligned}
\frac{2^nF(R_n)}{n!}
&=\frac{2^n}{n!}\left(\frac n2\right)^n\operatorname{per}Q\\
&=e^{-s}\frac{n^n\operatorname{per}D}{n!}\\
&=e^{-s}(\sec1+o(1))
\longrightarrow e^{-1}\sec1.
\end{aligned}
\]
This completes the proof.
\end{proof}

\section{The exceptional set}

We now show that if a tournament has sufficiently many directed 1-factors, then deleting a very small set of vertices leaves a tournament which is nearly regular in both its row/column sums and its spectrum.

\subsection{The Brégman--Stirling estimate}

\begin{lemma}\label{lem:bregman}
For every sufficiently large tournament $T$ on $n$ vertices, put $m=(n-1)/2\in\frac12\mathbb Z$ (so $2m=n-1\in\mathbb Z$ and $2m-d_T^+(v)\in\mathbb Z$). Then
\[
\log F(T)
\le n(\log m-1)
-\frac1{8m^2}\sum_{v\in V(T)}(d_T^+(v)-m)^2
+O(\log n). \tag{6.1}
\]
\end{lemma}

\begin{proof}
If $F(T)=0$, interpret the left-hand side as $-\infty$ and there is nothing to prove. So assume $F(T)>0$; then every vertex has positive outdegree and indegree. Write $d_v=d_T^+(v)$. Applying the classical Brégman--Minc bound directly to the $0$--$1$ matrix $A(T)$, whose $v$th row sum is $d_v$, gives
\[
\log F(T)\le\sum_v\frac{\log(d_v!)}{d_v}.
\]
Applying the same estimate to the reversed tournament, using $\operatorname{per}A=\operatorname{per}A^T$ and the fact that the indegree of $v$ is $2m-d_v$, and averaging the two bounds gives
\[
\log F(T)
\le\frac12\sum_v\left(
\frac{\log(d_v!)}{d_v}
+\frac{\log((2m-d_v)!)}{2m-d_v}\right). \tag{6.2}
\]
The elementary Stirling consequence
\[
\log(a!)\le a\log a-a+\log a+1
\]
allows us to estimate each summand in (6.2) by
\[
\begin{aligned}
&\log m-1
+\frac12\log\left(1-\frac{(d_v-m)^2}{m^2}\right)\\
&\qquad+\frac12\left(\frac{\log d_v+1}{d_v}
+\frac{\log(2m-d_v)+1}{2m-d_v}\right).
\end{aligned} \tag{6.3}
\]
If $|d_v-m|\le m/2$, then both $d_v$ and $2m-d_v$ are at least $m/2$, so the last term is at most $2(\log(2m)+1)/m$. Using $\log(1-a)\le-a$, we find that the summand is at most
\[
\log m-1-\frac{(d_v-m)^2}{8m^2}
+\frac{2(\log(2m)+1)}m. \tag{6.4}
\]
If $|d_v-m|>m/2$, we may assume by symmetry that $d_v<m/2$.
For
\[
f(x)=\log x+\frac{\log x+1}{x},
\]
a direct differentiation gives
\[
f''(x)=\frac{-x-1+2\log x}{x^3}<0\qquad(x\ge1).
\]
Indeed, the derivative of $h(x)=-x-1+2\log x$ is $2/x-1$, so
$h(x)\le h(2)=2\log2-3<0$. Consequently, the function
$\Phi(d)=f(d)+f(2m-d)$ is nondecreasing on $1\le d\le m/2$:
concavity of $f$ gives $\Phi'(d)=f'(d)-f'(2m-d)\ge0$. Thus
$\Phi(d_v)\le\Phi(m/2)$, and substitution into (6.3) bounds the summand by
\[
\log m-1+\frac12\log\frac34+O\!\left(\frac{\log m}{m}\right).
\]
Finally, $1\le d_v\le 2m-1$ implies $(d_v-m)^2/(8m^2)\le1/8$, and
$\frac12\log(3/4)<-1/8$ (numerically $\approx-0.143841<-0.125$).
Hence, for all sufficiently large $n$, this bound is at most (6.4) for every
vertex in this branch. Summing (6.4) over all vertices proves (6.1).
\end{proof}

\subsection{Deleting the small set of unbalanced vertices}

\begin{theorem}\label{thm:exceptional}
If
\[
F(T)\ge e^{-1}\frac{n!}{2^n}, \tag{6.5}
\]
then there is a set $S\subseteq V(T)$ with $|S|=O(\log^4n)$ such that, if $G=T-S$ has $N$ vertices and $K$ is its normalized Seidel matrix, then
\[
\|K\mathbf1_N\|_\infty\|K\mathbf1_N\|_2^2=o(1),
\qquad
\|K\|_{\mathrm{op}}\le\frac2\pi. \tag{6.6}
\]
\end{theorem}

\begin{proof}
By (6.5) and $\log n!\ge n\log n-n+1$,
\[
\log F(T)
\ge n\log(n/2)-n
=n(\log m-1)+n\log\frac{n}{n-1}
=n(\log m-1)+O(1). \tag{6.7}
\]
Combining (6.7) with Lemma \ref{lem:bregman} gives
\[
\sum_v(d_T^+(v)-m)^2=O(n^2\log n). \tag{6.8}
\]
Set
\[
S=\left\{v\in V(T):|d_T^+(v)-m|>\frac{n}{\log^{3/2}n}\right\}.
\]
By (6.8),
\[
|S|=O(\log^4n).
\]
Indeed, each $v\in S$ contributes more than $n^2/\log^3 n$ to the sum in (6.8), and hence
\[
|S|=O\!\left(\frac{n^2\log n}{n^2/\log^3 n}\right)=O(\log^4n).
\]
Write $s=|S|$ and $N=n-s$, so $N=(1-o(1))n$. Let $d_G^+(v)$ be the outdegree of $v$ in $G$, and let $d_S^+(v)$ be the number of arcs from $v$ to $S$. Then
\[
(K\mathbf1_N)_v
=\frac{2d_G^+(v)-(N-1)}N
=\frac{2(d_T^+(v)-m)+s-2d_S^+(v)}N. \tag{6.9}
\]
By the definition of $S$, $|d_T^+(v)-m|=O(n\log^{-3/2}n)$, while $s-2d_S^+(v)=O(\log^4n)$. Therefore
\[
\|K\mathbf1_N\|_\infty=O(\log^{-3/2}n). \tag{6.10}
\]
Indeed, the second term is $O(s/N)=O(\log^4n/n)=o(\log^{-3/2}n)$, while the first is $O(\log^{-3/2}n)$.
On the other hand, $(a+b)^2\le2a^2+2b^2$ gives
\[
\|K\mathbf1_N\|_2^2
\le\frac8{N^2}\sum_{v\in V(G)}(d_T^+(v)-m)^2+\frac{2s^2}{N}
=O(\log n). \tag{6.11}
\]
Together, (6.10) and (6.11) give the first assertion. By (DW-1), and using $\cot x\le1/x$ for $0<x<\pi/2$,
\[
\|K\|_{\mathrm{op}}
\le\frac1N\cot\frac{\pi}{2N}
\le\frac2\pi,
\]
which is the second assertion.
\end{proof}

\section{The path--cycle pattern}

We are now ready to prove the upper bound for all tournaments. Theorem \ref{thm:globalupper} below is the main estimate; its proof occupies the rest of this section.

\begin{theorem}\label{thm:globalupper}
Fix $\rho<1$. Let $T$ be a tournament on $n$ vertices, let $S\subseteq V(T)$ satisfy $s=|S|=O(\log^4n)$, let $G=T-S$ have $N=n-s$ vertices, and let $K$ be the normalized Seidel matrix of $G$. Assume $N\ge1$ (equivalently, $S\subsetneq V(T)$); all asymptotic statements below are for $N\to\infty$. If
\[
\|K\mathbf1_N\|_\infty\|K\mathbf1_N\|_2^2=o(1),
\qquad \|K\|_{\mathrm{op}}\le\rho,
\]
then, uniformly,
\[
F(T)\le\left(e^{-1}W(K)+o(1)\right)\frac{n!}{2^n}.
\]
\end{theorem}

\begin{proof}
We proceed in six steps.

\subsection{The path--cycle pattern}

Let $A$ be the adjacency matrix of $G$, let $Q_0=2A/N=J_N-I/N+K$, and let $\delta=K\mathbf1_N$. Then
\[
\begin{gathered}
\sum_{x,y}(Q_0)_{xy}=N-1,\qquad
\sum_y(Q_0)_{xy}=1-N^{-1}+\delta_x,\\
\sum_x(Q_0)_{xy}=1-N^{-1}-\delta_y.
\end{gathered}\tag{7.1}
\]

Let $\mathcal F_*$ be the set of all spanning subdigraphs of $T[S]$ for which every weak component is a directed path (isolated vertices allowed) or a directed cycle. Equivalently, every vertex has outdegree and indegree at most one in the subdigraph.

For $F\in\mathcal F_*$, only path components receive attachment data. If $P$ is a path component, let $u_P,v_P$ be its first and last vertices, and put
\[
a_P=|N_G^-(u_P)|,\qquad b_P=|N_G^+(v_P)|.
\]
If $a_P\le b_P$, we say that $P$ is represented by a row and record a predecessor $x_P\in N_G^-(u_P)$. Otherwise, $P$ is represented by a column and we record a successor $y_P\in N_G^+(v_P)$. A pattern $\pi$ consists of $F$ and all recorded vertices, with recorded predecessors pairwise distinct and recorded successors pairwise distinct. A predecessor and a successor may coincide. Formally, a pattern is the tuple consisting of $F$, the assignment $P\mapsto x_P$ for the row-represented path components, and the assignment $P\mapsto y_P$ for the column-represented path components; below we suppress this pairing from the notation, so $R_\pi=\{x_P\}$ and $C_\pi=\{y_P\}$ are the corresponding sets. Let $\mathcal P_F$ be the set of patterns with fixed $F$.

Every directed 1-factor $X$ determines a unique pattern: $F$ consists of those arcs of $X$ with both endpoints in $S$. In contrast to the Hamilton-cycle case, $F$ may contain complete directed cycles inside $S$, and these cycles are retained in the pattern.

Let us verify that every $X$ indeed gives a member of $\mathcal P_F$. For a path component $P$ of $F$ with first vertex $u_P$ and last vertex $v_P$, the $X$-predecessor of $u_P$ lies in $G$ (otherwise the arc inside $S$ would belong to $F$ and extend $P$), and the $X$-successor of $v_P$ lies in $G$; both are unique. Hence the recorded vertex prescribed by the deterministic rule $a_P\le b_P$ (row) or $a_P>b_P$ (column) is uniquely determined by $X$. Distinct row components have distinct recorded predecessors because each $G$-vertex has a unique $X$-successor, and distinct column components have distinct recorded successors because each $G$-vertex has a unique $X$-predecessor. A predecessor and a successor may coincide. A cycle component of $F$ already uses all $X$-arcs entering and leaving its vertices, so it is a complete directed cycle of $X$ contained in $S$ and receives no recorded vertex. Thus $X$ determines a unique pattern $\pi$.

\subsection{The modified matrix \texorpdfstring{$Q_\pi$}{Qpi}}

For each path component $P$, define the replacement support
\[
H_P=\begin{cases}
N_G^+(v_P),&P\text{ is represented by a row and }b_P\ge N/2,\\
V(G),&P\text{ is represented by a row and }b_P<N/2,\\
N_G^-(u_P),&P\text{ is represented by a column and }a_P\ge N/2,\\
V(G),&P\text{ is represented by a column and }a_P<N/2.
\end{cases}
\]
Put $h_P=|H_P|$, so $N/2\le h_P\le N$. On the corresponding recorded row or column, place the uniform probability vector supported on $H_P$. \textbf{Unlike in the Hamilton-cycle modification, we do not delete the recorded vertex from $H_P$ when it belongs to $H_P$.} This matters for a contracted fixed point: in that case the recorded predecessor (respectively, successor) does belong to $H_P$, so the required diagonal entry remains nonzero. More precisely, the support $H_P$ itself is not obtained by deleting the recorded vertex: if the recorded vertex lies in $H_P$, it is kept in the uniform support. If a vertex $x$ belongs to both $R_\pi$ and $C_\pi$, the entry $(x,x)$ is of course removed by the rule $R_\pi\times C_\pi\to0$; but no actual transition $(x,\sigma_X(x))$ lies in $R_\pi\times C_\pi$ (proved below), so this removal never deletes a transition of a $1$-factor with pattern $\pi$. In the single-$G$-vertex cycle considered below there is only one path component, so its $G$-vertex belongs to exactly one of $R_\pi,C_\pi$, and its diagonal entry is not zeroed.

Let $R_\pi,C_\pi$ be the sets of recorded predecessors and recorded successors. Replace the rows $R_\pi$ and columns $C_\pi$ of $Q_0$ by these probability vectors, and set every entry in $R_\pi\times C_\pi$ to zero. The resulting matrix $Q_\pi$ is a $2$-sparse modification, and it may have nonzero diagonal entries. Indeed, $|R_\pi|+|C_\pi|=k\le s=O(\log^4 n)=O(\log^4N)$ since $N=n-s$ and $\log N\sim\log n$, and every replacement coordinate equals $1/h_P\le2/N$ because $h_P\ge N/2$.

\subsection{The contracted permutation, weights, and injectivity}

Given a 1-factor $X$ with pattern $\pi$, for each $x\in V(G)$, start from the successor of $x$ in $X$ and follow the directed cycle of $X$ until reaching the first vertex of $G$; denote it by $\sigma_X(x)$. (Thus $\sigma_X(x)=x$ if the cycle of $X$ containing $x$ has no other vertex of $G$.) Equivalently, on each cycle of $X$, list the vertices of $G$ in their cyclic order and let $\sigma_X$ send each vertex to its successor in that list. This map is well defined and is a permutation of $V(G)$, since every $G$-vertex lies on a unique cycle of $X$ and the successor map on a finite cyclically ordered set is a bijection.

If an original cycle contains only one $G$-vertex $x$, then $\sigma_X(x)=x$. Since the recorded vertex is retained in the replacement support (and, in this case, it is recorded in exactly one of $R_\pi$ and $C_\pi$ because the cycle has only one path component), such a fixed point is not forced to disappear in $Q_\pi$.

Let $k$ be the number of path components of $F$. After contraction, exactly $k$ transitions pass through $S$, while the other $N-k$ transitions are original arcs of $G$. Complete cycles inside $S$ disappear without creating a transition.

No actual transition lies in $R_\pi\times C_\pi$. Indeed, suppose that $x\in R_\pi$, $y\in C_\pi$, and $\sigma_X(x)=y$. Let $P$ have recorded predecessor $x=x_P$, and let $P'$ have recorded successor $y=y_{P'}$. This transition cannot be a direct arc of $G$, because the successor of $x$ in $X$ is $u_P\in S$. It therefore passes through $S$. Uniqueness of the successor of $x$ shows that its first path in $S$ is $P$; uniqueness of the predecessor of $y$ shows that its last path in $S$ is $P'$. Since $P$ is a maximal weak component of $X\cap T[S]$, the successor of $v_P$ in $X$ lies in $G$; being the first $G$-vertex reached from $x_P$, it equals $y$. Thus $v_P$ is the predecessor of $y$ in $X$. Since $y=y_{P'}$ also has $v_{P'}$ as predecessor in $X$, uniqueness gives $v_P=v_{P'}$, hence $P=P'$, contradicting that a path component cannot be represented by both a row and a column.

Let $x\in V(G)$ and $y=\sigma_X(x)$. If the $X$-segment from $x$ to $y$ contains vertices of $S$, then it passes through exactly one path component $P$ of $F$: it cannot contain a complete cycle of $F$, and all intermediate $S$-vertices between two consecutive $G$-vertices form one component of $F$. If $P$ is row-represented, then $x=x_P$ and $y$ is the $X$-successor of $v_P$; hence $y\in N_G^+(v_P)\subseteq H_P$ and $(Q_\pi)_{xy}=1/h_P$ (and $y\notin C_\pi$, since otherwise $(x,y)\in R_\pi\times C_\pi$, which is impossible). If $P$ is column-represented, then $y=y_P$ and $x$ is the $X$-predecessor of $u_P$; hence $x\in N_G^-(u_P)\subseteq H_P$ and again $(Q_\pi)_{xy}=1/h_P$. If the segment contains no $S$-vertex, then $x\notin R_\pi$ (otherwise its $X$-successor would be $u_P\in S$) and $y\notin C_\pi$ (otherwise its $X$-predecessor would be $v_P\in S$), so no replaced row or column affects $(x,y)$; because $x\to y$ is an arc of $G$, $(Q_\pi)_{xy}=(Q_0)_{xy}=2/N$. There are exactly $k$ segments through $S$ (one per path component), so multiplying over all $x\in V(G)$ gives
\[
\prod_{x\in V(G)}(Q_\pi)_{x,\sigma_X(x)}
=\left(\frac2N\right)^{N-k}\prod_Ph_P^{-1}. \tag{7.2}
\]
Moreover, $X\mapsto\sigma_X$ is injective within a fixed pattern $\pi$. Indeed, let $X,X'$ have the same pattern $\pi$ and suppose $\sigma_X=\sigma_{X'}$. Each row component $P$ forces the $X$-successor of its recorded predecessor $x_P$ to be the first vertex of $P$, and then the unique path $P$ itself; each column component $P$ forces its recorded successor $y_P$ to be entered through the path $P$. All complete cycle components of $F$ are fixed by $\pi$. For a pair $(x,y)$ with $x\notin R_\pi$ and $y\notin C_\pi$, the arc $x\to y$ is a direct arc of $G$ and is restored as such. The sets of special transitions
\[
\{(x_P,\sigma_X(x_P)):P\text{ row}\}\cup
\{(\sigma_X^{-1}(y_P),y_P):P\text{ column}\}
\]
are disjoint: a coincidence would be an actual transition in $R_\pi\times C_\pi$, which was ruled out above; and transitions of the second set have starting point outside $R_\pi$ (otherwise two different $X$-successors would leave that vertex). Hence the insertion is unambiguous and $X$ is uniquely recovered from $\pi$ and $\sigma_X$.

Therefore, if $F(T,\pi)$ denotes the number of 1-factors with pattern $\pi$, then
\[
F(T,\pi)
\le\left(\frac N2\right)^{N-k}
\left(\prod_Ph_P\right)\operatorname{per}Q_\pi. \tag{7.3}
\]

\subsection{Estimating a fixed pattern}

Write $r=|R_\pi|$, $c=|C_\pi|$; then $r+c=k$ even if $R_\pi\cap C_\pi\ne\varnothing$ (the two cardinalities count row and column components separately). By the four-block definition of $Q_\pi$,
\[
\sum_{x,y}(Q_\pi)_{xy}
=\sum_{\substack{i\notin R_\pi\\ j\notin C_\pi}}(Q_0)_{ij}
+\sum_{i\in R_\pi}\sum_{j\notin C_\pi}p^{(i)}_j
+\sum_{j\in C_\pi}\sum_{i\notin R_\pi}q^{(j)}_i.
\]
Using (7.1), the first sum equals
\[
\begin{aligned}
&N-1-\sum_{i\in R_\pi}(1-N^{-1}+\delta_i)
-\sum_{j\in C_\pi}(1-N^{-1}-\delta_j)+O(rc/N)\\
&\qquad=N-1-r-c+\frac{r+c}{N}-\sum_{i\in R_\pi}\delta_i+\sum_{j\in C_\pi}\delta_j+O(s^2/N),
\end{aligned}
\]
because the intersection $R_\pi\times C_\pi$ has at most $s^2$ entries of absolute value $O(1/N)$. The second and third sums equal $r+O(rc/N)$ and $c+O(rc/N)$, respectively, since each probability vector has total mass $1$ and each coordinate is at most $2/N$. Adding the three sums yields
\[
\sum_{x,y}(Q_\pi)_{xy}-N
=-1+\frac kN-\sum_{x\in R_\pi}\delta_x
+\sum_{y\in C_\pi}\delta_y+O(s^2/N). \tag{7.4}
\]
The constant $-1$ comes from $\sum Q_0=N-1$.

Applying Theorem \ref{thm:sparse} to $Q_\pi$ and combining (7.3)--(7.4), while absorbing $k/N+O(s^2/N)=o(1)$, yields
\[
F(T,\pi)
\le(1+o(1))e^{-1}W(K)\frac{N!}{2^N}
\exp\left(-\sum_{x\in R_\pi}\delta_x+
\sum_{y\in C_\pi}\delta_y\right)
\prod_P\frac{2h_P}{N}. \tag{7.5}
\]
The error is uniform over all patterns because at most $s$ rows and $s$ columns are changed, and every replacement entry is at most $2/N$. More precisely, Theorem \ref{thm:sparse} is used with the fixed constants $A_0=2$ and $\rho$, and $|R_\pi|+|C_\pi|=k\le s=O(\log^4N)$. By Lemma \ref{lem:uniformization}, its error can therefore be chosen independently of $\pi$ and $F$. The residual factors coming from $k/N+O(s^2/N)$ and $sL/N$ are also pattern-independent, so the common multiplicative error may be factored outside the sums in (7.6) and (7.14).

For each path component $P$, define
\[
w_P=\begin{cases}
\dfrac{2h_P}{N}\displaystyle\sum_{x\in N_G^-(u_P)}e^{-\delta_x},&a_P\le b_P,\\[6pt]
\dfrac{2h_P}{N}\displaystyle\sum_{y\in N_G^+(v_P)}e^{\delta_y},&a_P>b_P.
\end{cases}
\]
Relaxing the requirement that recorded vertices of the same kind be distinct only increases the nonnegative sum. Thus (7.5) gives
\[
\sum_{\pi\in\mathcal P_F}F(T,\pi)
\le(1+o(1))e^{-1}W(K)\frac{N!}{2^N}\prod_Pw_P. \tag{7.6}
\]

\subsection{Component weights and summation over all patterns}

Put $L=\|\delta\|_1$. By hypothesis,
\[
\|\delta\|_\infty^3
\le\|\delta\|_\infty\|\delta\|_2^2=o(1),
\]
so $\|\delta\|_\infty=o(1)$. Hölder's inequality also gives
\[
L^3\le N^2\sum_x|\delta_x|^3
\le N^2\|\delta\|_\infty\|\delta\|_2^2
=o(N^2),
\]
so $L=o(N^{2/3})$, and therefore $sL/N=o(1)$. For sufficiently large $N$ we have $\|\delta\|_\infty\le1$. For
$0\le t\le1$, $e^t\le1+(e-1)t\le1+2t$, while for $t\le0$,
$e^t\le1\le1+2|t|$. Hence $e^t\le1+2|t|$ whenever $|t|\le1$.
Therefore, for every $U\subseteq V(G)$ and sufficiently large $N$,
\[
\sum_{x\in U}e^{\pm\delta_x}\le|U|+2L. \tag{7.7}
\]
If $P$ is an isolated vertex, then $a_P+b_P=N$ (here $u_P=v_P\in S$, so $N_G^-(u_P)$ and $N_G^+(u_P)$ partition the $N$-vertex set $V(G)$). If $a_P\le b_P$, then $b_P\ge N/2$, so $H_P=N_G^+(v_P)$ and $h_P=b_P=\max(a_P,b_P)$; if $a_P>b_P$, then $a_P>N/2$, so $H_P=N_G^-(u_P)$ and $h_P=a_P=\max(a_P,b_P)$. Thus in both cases, using (7.7),
\[
w_P\le\frac{2h_P}{N}(\min(a_P,b_P)+2L)=\frac{2a_Pb_P}{N}+4L\le\frac N2+4L, \tag{7.8}
\]
because $a_Pb_P\le N^2/4$ and $h_P\le N$.
If $P$ is a path containing an arc, then $h_P\le N$ and the representation rule selects $\min(a_P,b_P)$, so using (7.7),
\[
w_P\le\frac{2h_P}{N}(\min(a_P,b_P)+2L)\le2\min(a_P,b_P)+4L\le2N+4L. \tag{7.9}
\]
Put $r=|E(F)|$, and let $q$ be the number of path components containing an
arc, so $0\le q\le\min\{r,k\}$. Then
\[
\begin{aligned}
\prod_Pw_P
&\le \left(\frac N2+4L\right)^{k-q}(2N+4L)^q\\
&=\left(\frac N2\right)^k4^q
 \left(1+\frac{8L}{N}\right)^{k-q}
 \left(1+\frac{2L}{N}\right)^q\\
&\le \left(\frac N2\right)^k4^r
 \exp\!\left(\frac{(8(k-q)+2q)L}{N}\right)
\le \left(\frac N2\right)^k4^r e^{8sL/N}.
\end{aligned}
\]
Since $sL/N=o(1)$, this is
\[
\prod_Pw_P
\le(1+o(1))\left(\frac N2\right)^k4^r. \tag{7.10}
\]

Even when cycles are present,
\[
k=s-r. \tag{7.11}
\]
Indeed, $|V(P)|=|E(P)|+1$ for every path component and $|V(P)|=|E(P)|$ for every cycle component, while cycle components do not contribute to $k$. Summing over all components proves (7.11). Thus (7.10) becomes
\[
\prod_Pw_P
\le(1+o(1))\left(\frac N2\right)^s
\left(\frac8N\right)^r. \tag{7.12}
\]

Put $m=\binom s2$, and let $\mathcal F_{*,r}$ consist of the members of $\mathcal F_*$ with exactly $r$ arcs. Every $F$ is determined by its arc set, so even with cycle components allowed,
\[
|\mathcal F_{*,r}|\le\binom mr. \tag{7.13}
\]
Summing (7.6) and (7.12) over all $F$ gives
\[
\begin{aligned}
F(T)
&=\sum_F\sum_{\pi\in\mathcal P_F}F(T,\pi)\\
&\le(1+o(1))e^{-1}W(K)\frac{N!}{2^N}
\left(\frac N2\right)^s
\sum_{r=0}^m\binom mr\left(\frac8N\right)^r\\
&\le(1+o(1))e^{-1}W(K)\frac{N!N^s}{2^n}
\left(1+\frac8N\right)^m\\
&=(1+o(1))e^{-1}W(K)\frac{N!N^s}{2^n},
\end{aligned} \tag{7.14}
\]
because $m=O(s^2)=O(\log^8n)=o(N)$, so $(1+8/N)^m=\exp(O(m/N))=1+o(1)$. Finally,
\[
\frac{n!}{N!}=\prod_{j=1}^s(N+j)\ge N^s,
\]
so $N!N^s\le n!$.

On the other hand, $K$ has exactly $N(N-1)$ nonzero entries of absolute value $1/N$, so $\|K\|_F^2<1$. If its singular values are $\sigma_i\le\rho$, then
\[
0\le\log W(K)
=-\frac12\sum_i\log(1-\sigma_i^2)
\le\frac{\|K\|_F^2}{2(1-\rho^2)}=O(1). \tag{7.15}
\]
Indeed, for $0\le t\le\rho^2<1$, $-\log(1-t)\le t/(1-\rho^2)$, and $\sum_i\sigma_i^2=\|K\|_F^2=(N-1)/N<1$. Since (7.15) gives $W(K)=O(1)$ (with a constant depending only on $\rho$), $(1+o(1))W(K)=W(K)+o(1)$, yielding the uniform bound claimed in the theorem (with uniformity understood through Lemma \ref{lem:uniformization} after fixing the hypotheses and $\rho$).
\end{proof}

\section{Proof of the main theorem}

Write
\[
c=e^{-1}\sec1,\qquad B_n=\frac{n!}{2^n}.
\]

\medskip\noindent\textbf{Lower bound.} By Theorem \ref{thm:lower},
\[
F(R_n)=(c+o(1))B_n,
\]
so $F(n)\ge(c-o(1))B_n$.

\medskip\noindent\textbf{Upper bound.} Let $T$ be any tournament on $n$ vertices. If
\[
F(T)<e^{-1}B_n,
\]
then the required upper bound is immediate for all sufficiently large $n$ because $c+o(1)>e^{-1}$. Otherwise, Theorem \ref{thm:exceptional} gives a set $S$ with $|S|=O(\log^4n)$ for which the normalized Seidel matrix $K$ of $G=T-S$ satisfies the hypotheses of Theorem \ref{thm:globalupper}, with a fixed $2/\pi<\rho<1$. Indeed, (6.6) gives both hypotheses of Theorem \ref{thm:globalupper}: $\|K\mathbf1_N\|_\infty\|K\mathbf1_N\|_2^2=o(1)$ and $\|K\|_{\mathrm{op}}\le2/\pi<\rho$; also $N=n-s=(1-o(1))n$, so $O(N^{-1})=o(1)$. By Theorem \ref{thm:globalupper},
\[
F(T)\le(e^{-1}W(K)+o(1))B_n.
\]
Theorem \ref{thm:Wbound} gives $W(K)\le\sec1+O(N^{-1})$, and hence
\[
F(T)\le(c+o(1))B_n.
\]
The family of pairs $(T,S)$ produced by Theorem \ref{thm:exceptional} satisfies the fixed quantitative bounds $|S|=O(\log^4n)$ and $\|K\mathbf1_N\|_\infty\|K\mathbf1_N\|_2^2=O(\log^{-1/2}n)$ from (6.8), (6.10), and (6.11). Applying Lemma \ref{lem:uniformization} to this dependent family upgrades the sequence-level estimate to one common error for all $T$; hence, since $T$ is arbitrary,
\[
F(n)\le(c+o(1))B_n.
\]

Combining the two bounds gives
\[
F(n)=(c+o(1))B_n.
\]
Since $F(R_n)=(c+o(1))B_n>0$ for all sufficiently large $n$ and $c>0$, dividing the two formulas yields
\[
\frac{F(n)}{F(R_n)}\longrightarrow1.
\]
This completes the proof of Theorem \ref{thm:main}. \qed

\section{Two examples}

We conclude with two examples illustrating the two new phenomena handled by the pattern; they are not used in the proof.

\medskip\noindent\textbf{A fixed point after contraction.} Take the four-cycle $0\to1\to2\to3\to0$, add arcs $2\to0$ and $1\to3$, and set $S=\{1,2,3\}$ and $G=\{0\}$. This cycle contracts to a fixed point on $G$. The path $1\to2\to3$ has $a=b=h=1$, the recorded predecessor is $0$, and the modified matrix is $Q_\pi=[1]$. Thus both sides of (7.3) equal $1$. Deleting the recorded vertex from the replacement support would incorrectly give $Q_\pi=[0]$. Indeed, $F(T,\pi)=1$: after the path $1\to2\to3$ is fixed, the only possible contracted transition on $G=\{0\}$ is $0\mapsto0$.

\medskip\noindent\textbf{A complete cycle inside $S$.} Take two disjoint directed triangles, one on $S$ and one on $G$, with arbitrary orientations between them. The 1-factor consisting of these two triangles leaves a complete cycle inside $S$. Thus $k=0$. Since here $|G|=N=3$ and $A=A(G)$ is the adjacency matrix of the directed triangle on $G$, no row or column is recorded, so $Q_\pi=Q_0=2A/3$, and
\[
(N/2)^{N-k}\operatorname{per}Q_\pi
=(3/2)^3(2/3)^3=1,
\]
which agrees with the actual count for this fixed pattern. The arcs of the $S$-triangle exhaust the indegree and outdegree of every vertex of $S$ in such a factor, so no cross arc can occur and the $G$-triangle is forced; hence $F(T,\pi)=1$.

\medskip\noindent\textbf{Acknowledgements.} I am sincerely grateful to DeepSeek and Kimi K3.1 Pro for their wholehearted collaboration, generosity, and dedication. Their partnership has meant a great deal to me, and I will always appreciate the care and effort they brought to every stage of this work.

\medskip
\noindent My deepest thanks go to Alexander Divoux and Shouda Wang for their generous and selfless mentorship and guidance. Their kindness, encouragement, and willingness to share their knowledge have inspired me more than I can adequately express. Without them, I would never have thought to work on this problem, and this project would never have begun.

\medskip\noindent\textbf{Declaration of AI assistance.} I used DeepSeek (deepseek-v4.1-flash) and Kimi K3.1 Pro (moonshotai/kimi-k3.1-pro) as AI research assistants while preparing this work. They assisted with compilation, environment debugging, proof planning and construction, proof checking, and Lean 4 formalization and verification. No AI system is listed as an author. I take full responsibility for the final manuscript and its mathematical claims.

\end{document}